\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A vertex and its neighbours in the polar of the 105th cyclotomic polytope},
 pdfauthor={a1gaoshanlaiyige},pdfsubject={Lattice polytopes and growth series}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\bign}{3\,628\,800}
\newcommand{\largegap}{401\,577\,523\,200}
\newcommand{\smallgap}{8\,059\,564\,800}
\newcommand{\bigv}{3\,871\,929\,600}
\title{A vertex and its neighbours in the polar of the\\105th cyclotomic polytope}
\author{a1gaoshanlaiyige}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
We give a small integer certificate for a facet of lattice height two
and normalized volume $2221$ in the 105th cyclotomic polytope. Its
orbit has $\bign$ members. Comparing the two leading coefficients
of a growth count and an Ehrhart count proves non-palindromicity of
the coordinator polynomial $h_{105}$ without a normality hypothesis.
An additional exact computation finds all $1824$ edges at the dual
vertex. The central vertex, its neighbours and their coordinate
permutations account for $\bigv$ distinct nonintegral polar vertices
and give $2h'_{105}(1)-48h_{105}(1)\ge\largegap$.
\end{abstract}

\section{Two bounds from one table}
Let $\zeta$ be a primitive 105th root of unity and let $L=\Z[\zeta]$.
We work in the $48$-dimensional space $V=L\otimes_{\Z}\R$. Put
\[
 M=\{\zeta^j:0\le j<105\},\quad C=\conv(M),\quad
 C^\circ=\{f\in V^*: f(v)\le1\ \text{for all }v\in M\}.
\]
The steps span $V$ and sum to zero, so $0$ is interior to $C$.
For $x\in L$ write $\ell(x)$ for the least number of steps from $M$
with sum $x$, allowing repetitions and the empty sum. We take the 105 roots themselves as steps. The negative of one step is the sum of the other
104, so all lengths are finite. The coordinator polynomial $h=h_{105}$
is specified by
\[
       \sum_{x\in L}z^{\ell(x)}=\frac{h(z)}{(1-z)^{48}}.
\]

For a rational functional $f$, its denominator is the least positive $b$
such that $bf\in L^\vee$. For a facet $F$ of $C$, let $v_F$ denote
$47!$ times its volume, normalized in the lattice parallel to $F$.
Write $b_F$ for its lattice height above $0$. The vertex of $C^\circ$
dual to $F$ has denominator $b_F$, since $F$ is cut out by a primitive
integral functional at level $b_F$.

\begin{theorem}\label{th:hand}
There is an orbit of $\bign$ facets with $b_F=2$ and $v_F=2221$.
In particular
\[
             2h'(1)-48h(1)\ge\smallgap,
\]
and $h$ is not palindromic.
\end{theorem}

\begin{theorem}[Computer-assisted refinement]\label{th:star}
The polar vertex in Theorem~\ref{th:hand} has exactly $1824$ neighbours.
Under independent coordinate permutations, the centre and all its
neighbours generate $916$, $136$ and $15$ orbits of denominators
$2$, $3$ and $4$, respectively, each of size $\bign$. Thus the polar has
at least $\bigv$ distinct nonintegral vertices. Their dual facets give
\[
              2h'(1)-48h(1)\ge\largegap .
\]
\end{theorem}

Beck and Ho\c{s}ten~\cite[Conjecture~4]{BH} conjectured that $h_{105}$
is not palindromic. They already credit Sullivant with a computation
of nonreflexivity and discuss the link with growth under a normality
assumption. Cornelissen, Hokken and Ringeling~\cite[Remark~4.1.12]{CHR}
highlight a distinction between face-poset duality and lattice polarity.
We check the lattice explicitly for the normalization used below.
The counting comparison and central table come from the earlier
notes~\cite{notes}. The volume certificate and the enumeration of the
neighbours extend those arguments. We make no claim of an exhaustive
enumeration of polar vertices.

\section{A one-sided comparison}\label{sec:count}

Let $r=48$, $W(k)=\#\{x:\ell(x)\le k\}$ and $E(k)=\#(kC\cap L)$.
The graded semigroup generated by $(0,1)$ and $(v,1)$ for $v\in M$
has $W(k)$ elements in degree $k$ and generates $L\times\Z$ as a group.
Its algebra over a field is standard graded of dimension $r+1$.
The Hilbert series theorem~\cite{Eis} gives
$\sum_k W(k)z^k=h(z)/(1-z)^{r+1}$ with $h\in\Z[z]$.
Multiplying any nonzero $x$ by the roots gives $105$ distinct elements
of the same length. Consequently
\begin{equation}\label{eq:mod}
                  h(z)\equiv(1-z)^r\pmod {105}.
\end{equation}
If $h$ were palindromic, its leading coefficient would be $h(0)=1$.
Reduction modulo $3$ would preserve its degree, forcing $\deg h=r$.
Differentiating $h(z)=z^r h(1/z)$ would then give $2h'(1)=rh(1)$.

\begin{lemma}\label{lem:count}
With the lattice normalizations above,
\[
             2h'(1)-rh(1)\ \ge\ \sum_F (b_F-1)v_F .
\]
\end{lemma}
\begin{proof}
Write $U$ for the volume of $C$ in a lattice measure giving $L$
covolume one. Summing the pyramids from $0$ to each facet gives
$r!U=\sum_F b_F v_F$. Ehrhart reciprocity~\cite{BR} gives
\[
 E(k)=Uk^r+\frac{\sum_F v_F}{2(r-1)!}k^{r-1}+O(k^{r-2}).
\]
Indeed, to leading order the boundary count is the sum of the facet
counts. Subtracting the interior count $(-1)^r E(-k)$ from $E(k)$
doubles the coefficient of $k^{r-1}$.

For a fixed integer $c$ and all $k\ge c$ we have
\[
                       E(k-c)\le W(k)\le E(k).
\]
For the left inequality, take $c$ to bound the lengths of all lattice
points in the bounded set $\sum_{v\in M}[0,1]v$. Express a lattice point
of $(k-c)C$ using nonnegative coefficients summing to $k-c$ and round
each coefficient down. The residual point belongs to this set. The right
inequality follows from $0\in C$.

For $h(z)=\sum h_j z^j$, coefficient extraction for large $k$ gives
\[
\begin{aligned}
 W(k)&=\sum_j h_j\binom{k+r-j}{r}\\
     &=\frac{h(1)}{r!}k^r+
       \frac{(r+1)h(1)-2h'(1)}{2(r-1)!}k^{r-1}+O(k^{r-2}).
\end{aligned}
\]
The two bounds imply $h(1)=r!U$. Comparing the next coefficients
using only $W(k)\le E(k)$ gives the result. In particular we do not
require every lattice point of $kC$ to be a sum of at most $k$ steps.
\end{proof}

\section{The lattice and the central vertex}\label{sec:table}
Index the roots by
\[
 v_{ijk}=\zeta^{35i+21j+15k},\qquad
 0\le i<3,\quad 0\le j<5,\quad 0\le k<7 .
\]
These are all distinct by reduction of the exponent modulo $3,5,7$.
A line is obtained by varying one coordinate. The roots on any line
sum to zero. Deleting the last index of each axis leaves 48 roots which
span $L$ by these relations, hence form a $\Z$-basis. In this basis a
root column is a tensor product of three columns, one per axis of
length $p$. Use the corresponding unit vector for each of its first
$p-1$ positions and a column of minus ones for the last.

The slacks $w_{ijk}=1-f(v_{ijk})$ identify $C^\circ$ with the
nonnegative arrays whose line sums are $3,5,7$ in the three directions.
In fact the basis specifies $f$ uniquely, and the line equations recover
the omitted entries by induction on the number of last indices.
Moreover $bf\in L^\vee$ if and only if $bw$ is integral for a positive
integer $b$. Independent permutations of the three index sets act by
lattice automorphisms on $L$, since assignment on the basis extends
by the line relations and inverse permutations give the inverse maps.

The following array $N$ is twice the slack of the central point.
The three blocks have $i=0,1,2$ from left to right, rows indexed by $j$
and columns by $k$.
\[
\setlength{\arraycolsep}{3pt}
N=\left(
\begin{array}{rrrrrrr|rrrrrrr|rrrrrrr}
0&3&2&2&1&6&0&3&0&0&0&5&0&6&3&3&4&4&0&0&0\\
4&0&0&0&6&0&4&0&0&0&6&0&6&2&2&6&6&0&0&0&0\\
1&0&0&0&3&4&6&0&5&6&0&3&0&0&5&1&0&6&0&2&0\\
0&6&2&6&0&0&0&6&0&4&0&2&0&2&0&0&0&0&4&6&4\\
5&1&6&2&0&0&0&1&5&0&4&0&4&0&0&0&0&0&6&2&6
\end{array}
\right).
\]
Line sums are $6,10,14$, respectively. At $(0,0,4)$ the entry is $1$,
so the denominator is exactly two. Number the cells by $35i+7j+k$.
This numbering differs from the exponent of the root.

The 52 zero cells index the active roots. Put $X=[B\ E]$ for the matrix
of their columns, reserving cells $(90,91,94,101)$ in this order for
$E$ and using increasing order for the other 48 columns in $B$.

\begin{lemma}\label{lem:basis}
The columns of $B$ span an index-two sublattice of $L$. In particular,
$|\det B|=2$ and the specified point is a vertex of the polar.
\end{lemma}
\begin{proof}
In the quotient by these columns, mark the 48 cells of $B$ as zero.
In each round, mark the last unmarked cell of every line with exactly
one unmarked cell, updating simultaneously. The line relations justify
each mark. The six rounds add $14,8,8,5,4,2$ cells. The remaining cells
can be listed in the order
\[
 1,29,28,14,18,4,39,53,50,64,63,35,70,84,85,71 .
\]
Each consecutive pair lies on a line whose other cells are marked.
Thus their images alternate between a generator and its negative.
The fourth and fourteenth entries, $14$ and $84$, also lie on the
line $(14,49,84)$ with $49$ marked. Hence twice the generator is zero.
The functional $2f\bmod 2$ kills $B$ and is nonzero at cell $4$, so
the quotient has order two. The active equations determine $f$ uniquely.
\end{proof}

The sums of the squares of $N$ on the three $i$-slices are
$326,334,336$, and on the five $j$-slices they are
$174,220,198,204,200$. A stabilizing permutation fixes both axes.
The seven pairs $(N_{00k},N_{04k})$ are
\[
            (0,5),(3,1),(2,6),(2,2),(1,0),(6,0),(0,0).
\]
They distinguish the last axis. Thus the stabilizer is trivial and the
orbit has $3!\,5!\,7!=\bign$ elements.

\section{A determinant formula for facet volumes}\label{sec:lift}

We give the formula for any facet at lattice height $b$. Let the active
columns of that facet be $X=[B\ E]$, with $B$ nonsingular of size $48$
and $E$ having $e$ columns. Put
\[
 D=|\det B|,\qquad
 G=\begin{pmatrix}-B^{-1}E\\I_e\end{pmatrix}.
\]
When $e=0$ the normalized volume is $D/b$. For $e>0$, write $G_J$ for
the square submatrix on a set $J$ of $e$ rows. Choose $\omega\in\R^e$
outside the spans of all sets of fewer than $e$ rows.

\begin{lemma}\label{lem:volume}
The normalized volume of the facet is
\begin{equation}\label{eq:volume}
 \frac{D}{b}\sum_J|\det G_J|,
 \qquad
 J\ \text{such that }\det G_J\ne0\ \text{and }G_J^{-\mathsf T}\omega>0 .
\end{equation}
The inequality is strict in every coordinate. Equal rows may be
grouped by type, weighting each selected set by the product of its
multiplicities.
\end{lemma}
\begin{proof}
For $I$ complementary to $J$, expanding the corresponding minor of
$[I_{48}\ B^{-1}E]$ along the unit columns gives
$|\det X_I|=D|\det G_J|$. The simplex on these 48 columns has
normalized facet volume $|\det X_I|/b$, by forming its pyramid with $0$.

Lift each column to height given by the corresponding entry of
$c=(0^{48},\omega^{\mathsf T})^{\mathsf T}$, viewing $c$ as a column.
On the affine hull of the facet all affine functions are restrictions
of linear functions on $V$, because this hull misses $0$.
For nonsingular $X_I$ take the unique linear function $\lambda$ with
$X_I^{\mathsf T}\lambda=c_I$. The residual heights
$s=c-X^{\mathsf T}\lambda$ vanish on $I$ and satisfy
$G_J^{\mathsf T}s_J=G^{\mathsf T}c=\omega$, since $XG=0$.
The simplex lies on the lower hull exactly when $s_J\ge0$. A zero
coordinate would put $\omega$ in one of the excluded spans.

Every full-dimensional projected lower face contains 48 affinely
independent points, so this argument also shows that each such face is
a simplex. Their projections cover the facet with disjoint interiors,
by taking the least height over each point of the facet. This gives
\eqref{eq:volume}. Repeated rows cannot occur in a nonsingular selection.
\end{proof}

\section{A hand computation of the central volume}\label{sec:hand}
For the table of Section~\ref{sec:table} we have $D=b=2$ and $e=4$.
Table~\ref{tab:g} gives the entire matrix of relations, grouped by row
value. The last four rows in the chosen column order of $X$ form $I_4$.
The remaining entries can be checked by multiplying $XG$ using the
tensor coordinates of Section~\ref{sec:table}. Equivalently, for each
column of $G$ fill the inactive cells with zeros. For every cell in the
48-element basis take the alternating sum over replacing any subset of
its three indices by the corresponding last index. The 48 sums are
zero for each of the four columns, which checks $XG=0$.

\begin{table}[ht]
\centering\small
\caption{Rows of $G$ for the central facet. Each listed index is a cell
number.}\label{tab:g}
\begin{tabular}{@{}rrrrl@{\qquad}rrrrl@{}}
\toprule
\multicolumn{4}{c}{Row} & Cells & \multicolumn{4}{c}{Row} & Cells\\
\midrule
 1& 1& 0& 0&10,55,80 & 0& 1& 0& 0&91\\
 1& 1& 0&-1&12,82    & 0& 1&-1& 0&21,25,37,65\\
 1& 0& 0& 0&83,90    & 0& 1& 0&-1&32,67,69\\
 0& 0& 1& 0&92,93,94 &-1& 0&-1& 0&27,44\\
 0&-1& 1& 0&16,57,59,86 &-1& 0& 0&-1&34\\
 0& 0& 0& 1&40,54,98,99,100,101 &-1&-1& 0& 0&6,42,43,46\\
 0&-1& 0& 1&61 & 0&-1& 0& 0&74,76,81,88\\
 0& 0&-1& 0&26 & 0& 0& 0&-1&33\\
\midrule
 0&0&0&0&\multicolumn{6}{l}{0,8,9,15,17,36,38,49,52,75}\\
\bottomrule
\end{tabular}
\end{table}

Take $\omega=(1,10,100,1000)^{\mathsf T}$. For any four independent
rows, each Cramer numerator is a nonzero integer polynomial evaluated
at $10$. Its coefficients are three-row minors of absolute value at
most $6$, so its leading term dominates. Since every independent set
extends to a basis, this proves genericity. In a nonnegative
representation the first, third and fourth coordinates require
distinct rows of the following forms, respectively.
\[
 a=(1,\alpha,0,-\delta),\qquad b'=(0,-\beta,1,0),\qquad
 d=(0,-\epsilon,0,1).
\]
Here $(\alpha,\delta)$ ranges over $(1,0),(1,1),(0,0)$ with respective
multiplicities $3,2,2$. The values $0,1$ of $\beta$ have multiplicities
$3,4$, and those of $\epsilon$ have multiplicities $6,1$.

Denote the fourth row by $q$ and write
$\omega^{\mathsf T}=x a+y b'+z d+t q$ with nonnegative coefficients.
Put $\kappa=\alpha-\epsilon\delta\in\{0,1\}$. Elimination gives
\begin{align*}
 x&=1-q_1t,\quad y=100-q_3t,\quad z=1000+\delta x-q_4t,\\
 \Delta t&=10-\kappa+100\beta+1000\epsilon,\qquad
 \Delta=q_2-\kappa q_1+\beta q_3+\epsilon q_4 .
\end{align*}
The absolute determinant is $|\Delta|$. The right-hand side is at
least nine, so both $\Delta$ and $t$ are positive. If $q_1=1$, then
$\Delta\le1$, forcing $x<0$. If $q_3=1$, positivity of $\Delta$ forces
$q=(0,0,1,0)$ and $\beta=1$, giving $t>100$ and $y<0$.
If $q_4=1$, it forces $q=(0,0,0,1)$ and $\epsilon=1$, giving
$t\ge1009$ and $z<0$.

Thus $q_1,q_3,q_4$ are nonpositive, making $x,y,z$ strictly positive.
Substitution from Table~\ref{tab:g} leaves exactly the following options.
Each has $\Delta=1$.
\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
$q$ & Multiplicity & Condition\\\midrule
$(0,1,0,0)$   &1& always\\
$(0,1,-1,0)$  &4& $\beta=0$\\
$(0,1,0,-1)$  &3& $\epsilon=0$\\
$(-1,0,-1,0)$ &2& $\kappa=1$ and $\beta=0$\\
$(-1,0,0,-1)$ &1& $\alpha=1$ and $\epsilon=0$\\
\bottomrule
\end{tabular}
\end{center}

In particular, $a,b',d$ are unique in each accepted set. The available
multiplicity for $q$ is
\[
 1+4(1-\beta)+3(1-\epsilon)+2\kappa(1-\beta)+\alpha(1-\epsilon).
\]
Multiply by the multiplicities of $a,b',d$ and sum over $\beta,\epsilon$
and then over the three choices of $a$. The respective subtotals give
\[
                    v_F=1029+674+518=2221.
\]
All coordinate permutations preserve normalized volume and lattice
height. Therefore the contribution of the orbit to Lemma~\ref{lem:count}
is $\bign\cdot2221=\smallgap$. Together with \eqref{eq:mod}, this
proves Theorem~\ref{th:hand}.

\section{Enumerating the adjacent vertices}\label{sec:star}

This section proves Theorem~\ref{th:star} by a finite computation.
We give the complete enumeration rules and intermediate counts. The
input consists of the central table and the dimensions $3,5,7$.
All rank, sign and equality tests can be performed over the integers.

\subsection{Positive relations and the first blocking cell}

At the central vertex a feasible infinitesimal change of the slack must
be nonnegative on the active cells. Restriction to those cells identifies
the tangent cone with
\begin{equation}\label{eq:cone}
        \{s\in\R^{52}:s\ge0,\ G^{\mathsf T}s=0\}.
\end{equation}
Indeed, a slack change has the form $v\mapsto u(v)$ for a linear
functional $u$. Its active values lie in the image of $X^{\mathsf T}$,
which equals the kernel of $G^{\mathsf T}$ by dimension. These values
determine $u$ because $B$ is a basis over $\R$. All inactive cells
have strictly positive slack, so every such direction is feasible
for a short positive interval.

A support $S$ gives an extreme ray precisely when the rows of $G$
indexed by $S$ have rank $|S|-1$ and their unique relation up to scale
has coefficients all strictly positive after a possible sign change.
Indeed, an additional independent relation on the support would allow
small perturbations in both directions. Conversely, any nonnegative
decomposition is confined to the same support. In particular,
$1\le |S|\le5$. A zero row gives a singleton support. Equal rows
cannot both occur, since their difference gives a mixed-sign relation.

Here is a short enumeration of all the supports.
\begin{enumerate}
\item For $m=1,\ldots,5$, choose $m$ different row types from the 17 in
Table~\ref{tab:g}, including the zero type among the candidates.
\item In the $m\times4$ matrix of chosen rows, try each set of $m-1$
columns. Delete row $i$ for $i=1,\ldots,m$ and multiply the resulting
minor by $(-1)^{i-1}$. Use the first nonzero vector of minors. An empty
determinant is one. Discard the selection if there is no such vector.
\item Keep the selection if this vector annihilates all four columns
and has one strict sign. Orient it positively and divide by the gcd.
For each selected type choose one of its cells independently and use
these coefficients for $s$, with zeros elsewhere.
\end{enumerate}
The nonzero minor certifies rank at least $m-1$, while annihilation
certifies rank at most $m-1$. This gives the following counts.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Support size &1&2&3&4&5&Total\\ \midrule
Selections of types&1&6&10&14&9&40\\
Supports of cells&10&44&232&664&874&1824\\
\bottomrule
\end{tabular}
\end{center}

For each ray put $u=B^{-\mathsf T}s_B$, where $s_B$ is the restriction
to the first 48 active columns, and set $\rho_j=2u(v_j)$ for every cell
number $j$. These are integers by Lemma~\ref{lem:basis}. The array at the
other end of the edge is
\begin{equation}\label{eq:next}
  w'=\frac{N+\tau\rho}{2},\qquad
  \tau=\min_{\rho_j<0}\frac{N_j}{-\rho_j}.
\end{equation}
The line sums of $\rho$ vanish, so $\rho$ has a negative entry. Formula
\eqref{eq:next} follows by moving along the extreme ray until the first
new constraint becomes active. The extreme rays of a vertex tangent
cone are exactly the directions of its incident edges. Thus this
procedure enumerates every neighbour. In each case write $w'=n/b$
with $b>0$ and $\gcd(b,n_0,\ldots,n_{104})=1$. Checking the 71 line sums
and comparing the resulting integer tuples yields 1824 distinct endpoints.

\clearpage\subsection{Exact orbit comparison}

For each fixed denominator, sort the three first-axis slices of $n$ by
the sorted lists of their entries. Independently do the same for the five
second-axis slices. These two lists of keys are invariant under reordering
the other axes. Enumerate every ordering inside the ties on both axes.
For each pair of orders, sort the seven columns as vectors of length 15
in the resulting order. Retain the lexicographically least list of columns.
This gives a canonical representative. Permuting the original table does
not change the set of candidate lists, and every candidate is a permutation
of the original table.

For every pair of orders attaining the minimum, take the product of the
factorials of the multiplicities of identical columns. Summing these
products counts the permutations carrying the given point to its
representative, hence gives the stabilizer order. In the following table
the centre is excluded. Its canonical representative is absent from the
neighbour list.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$b$ & Neighbours & Orbits & Stabilizer of order 2 & Vertices in orbits\\
\midrule
1&756&739&6&$2\,670\,796\,800$\\
2&917&915&0&$3\,320\,352\,000$\\
3&136&136&0&$493\,516\,800$\\
4&15&15&0&$54\,432\,000$\\
\bottomrule
\end{tabular}
\end{center}
All remaining stabilizers are trivial. Including the centre gives
$(1+915+136+15)\cdot\bign=\bigv$ nonintegral vertices. Counting also
the integral ones gives $6\,542\,726\,400$ vertices in this union of orbits.

\subsection{A second volume computation}

Apply Lemma~\ref{lem:volume} to the active columns of one representative
of each nonintegral neighbour orbit. The following details specify the
arithmetic for reproducing the sum.
\begin{enumerate}
\item Start with the active columns in cell order, using the tensor
coordinates of Section~\ref{sec:table}. Eliminate in successive coordinate
rows, choosing the first available nonzero pivot column and swapping it
into the next basis position. Write the resulting split as $[B'\ E']$,
let $D'=|\det B'|$, and set $e=\#E'$. For $e=0$ record $D'/b$.
\item Otherwise form the integer matrix
\[
        H=D'\begin{pmatrix}-(B')^{-1}E'\\I_e\end{pmatrix}.
\]
For every choice of $e$ distinct nonzero row types let $A$ be their
square matrix. Skip singular choices. For row $i$ of $A$, find the
rightmost nonzero cofactor in that row. Keep the choice if for every
$i$ this cofactor has the same sign as $\det A$.
\item Add $|\det A|/(b(D')^{e-1})$ multiplied by the product of the
selected row multiplicities. The result is the normalized volume.
\end{enumerate}
Indeed, in Cramer's rule take $\omega=(1,T,\ldots,T^{e-1})^{\mathsf T}$
for sufficiently large positive $T$. The cofactor test reads the leading
nonzero term of the determinant with the indicated row replaced by
$\omega^{\mathsf T}$. Each such polynomial is nonzero for an invertible
$A$. This also proves genericity, since every independent set of rows
extends to a basis. Scaling the relation matrix by $D'$ produces the
factor $(D')^{e-1}$ in the denominator. Reversing all cofactor tests,
equivalently replacing $\omega$ by $-\omega$, gives the same volume
for every representative.

\par\penalty-200
The table gives sums of normalized volumes with one facet per orbit,
grouped by height $b$ and excess $e$. The integral facets carry weight
zero in Lemma~\ref{lem:count} and are omitted.
\begin{center}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$b\backslash e$ & 0&1&2&3&4&5&Total\\
\midrule
2&235&2395&13577&41986&37760&10469&106422\\
3&71&391&481&0&0&0&943\\
4&10&35&0&0&0&0&45\\
\bottomrule
\end{tabular}
\end{center}
The centre contributes its own $2221$, so the required lower bound is
\[
 \bign\bigl(2221+106\,422+2\cdot943+3\cdot45\bigr)=\largegap .
\]
This finishes the computation for Theorem~\ref{th:star}.

\paragraph{Reproduction.}
Download both scripts from the
\href{https://github.com/a1gaoshanlaiyige/math-research-notes/tree/third-look-2026-12-16/third-look}{versioned supplement}.
With Python 3.10 or later, run the following in the same directory,
using a new output path.
\begin{verbatim}
python3 verify_facet.py
python3 check_star.py --csv neighbours.csv
\end{verbatim}
\noindent To recover the table,
discard orbit zero and height one, take just one row per orbit and sum
the volumes by denominator and number of active cells minus $48$.
Two height-two orbits each occur twice among the neighbours.

\paragraph{Verification and provenance.}
The underlying table and the one-sided comparison are from the author's
research archive~\cite{notes}. Earlier Lean proofs cover the central
vertex, its exact denominator and the size of its orbit. The counting
argument, the facet volumes and the neighbour enumeration are outside
that formalization. The enumeration was checked independently in the
power basis using reduction modulo $\Phi_{105}$. Both calculations gave
the same orbit classes and nonintegral facet volumes. AI assisted the
earlier research. OpenAI Codex derived the additional volume and
adjacency calculations, implemented the exact checks and prepared this
manuscript. This preprint has not undergone external peer review.

\noindent{\footnotesize \copyright\ 2026 a1gaoshanlaiyige.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}